\documentclass[11pt]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\title{The sharp finite-bandwidth hole cost of a calibrated leviton}
\ifdefined\AnonymousBuild
 \author{Anonymous author}\hypersetup{pdfauthor={}}
\else
 \author{Lin Tao\\ Independent Researcher, Shanghai, China\\
 \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
 \href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
 \hypersetup{pdfauthor={Lin Tao}}
\fi
\date{}
\begin{document}
\maketitle
\begin{abstract}
We minimize the number of extra holes per period in a zero-temperature Floquet model for one channel with energy-independent transmission with a hard voltage Fourier cutoff. We fix one mean electron per period, the calibrated first voltage harmonic \(a\in(0,1)\), and a finite mean-square cap at least as large as the corresponding Poisson train's power. Over all such drives of degree at most \(M\), the minimum is asymptotic to \(a^{2M+2}/[(1-a^2)M]\). The truncated Poisson train attains the sharp prefactor. An independently variable higher harmonic cannot improve that prefactor: global degree-one rigidity reduces the nonlinear optimization to a weighted Fourier bound with a forced tail. The result concerns the full admissible degree class at fixed calibration, not a joint limit in \(a\) or an experimental bandwidth specification.
\end{abstract}

\section{Model, theorem and noise normalization}
Use \(\theta=2\pi f t\) and normalized circle measure, with Fourier convention \(v(\theta)=\sum_k v_ke^{ik\theta}\). Let \(\nu=eV/(2\pi\hbar f)\) be the real normalized voltage and \(g=\exp(i\int^\theta\nu)\), up to a constant phase. Fix
\[
 0<a<1,\quad P\ge\frac{1+a^2}{1-a^2},\quad
 \nu_0=1,\quad \nu_1=a,\quad \nu_k=0\ (|k|>M),\quad
 \|\nu\|_2^2\le P<\infty .
\]
Reality fixes \(\nu_{-1}=a\). Bandwidth is imposed on \(\nu\), not on \(g\).

With this sign convention the physical scattering phase is \(\overline g\); \(e^{-ik\theta}\) shifts energy up by \(k\hbar 2\pi f\). Let \(P_0\) denote the initial Fermi projection in each Floquet ladder and \(P_1=UP_0U^*\) the phase-driven projection. Counting the occupied-to-empty and empty-to-occupied band pairs gives the particle and hole numbers per period
\[
   N_e=\sum_{k>0} k|g_k|^2,\qquad
   N_h=\sum_{k<0}|k||g_k|^2,\qquad N_e-N_h=1 .
\]
The last identity follows from Parseval for the winding integral. For a partitioner of energy-independent transmission \(\mathcal T\), the output covariance is \(C=\mathcal T P_1+(1-\mathcal T)P_0\). Its particle-number variance per period is \(\operatorname{tr}C(1-C)=\mathcal T(1-\mathcal T)\operatorname{tr}(P_1-P_0)^2=\mathcal T(1-\mathcal T)(N_e+N_h)\). Thus the symmetrized zero-frequency excess noise, subtracting the equal direct-current drive, is \(4e^2 f\mathcal T(1-\mathcal T)N_h\), in the conventions of the partition-noise readout \cite{Dubois}. All claims below are at zero temperature in this Floquet model.

\begin{theorem}
The infimum over the entire admissible voltage degree class satisfies
\[
       \inf N_h=\frac{a^{2M+2}}{(1-a^2)M}\,(1+o(1)),\qquad M\to\infty .
\]
The truncated Poisson train
\(\nu^{[M]}=1+2\sum_{k=1}^M a^k\cos(k\theta)\)
attains the leading constant and is eventually nonnegative.
\end{theorem}

\section{Uniform rigidity at fixed calibration}
Write \(\|u\|_{\dot H^{1/2}}^2=\sum_k |k||u_k|^2\). The energy excess is \(\|g\|_{\dot H^{1/2}}^2-1=2N_h\). Degree-one quantitative rigidity of Deng, Sun and Wei \cite[Theorem~1.3]{DSW}, transferred to the circle by the conformally invariant fractional seminorm, gives
\[
 B=e^{i\gamma}B_\zeta,\qquad B_\zeta(z)=\frac{z-\zeta}{1-\bar\zeta z},
 \quad |\zeta|<1,\qquad
 \|g-B\|_{\dot H^{1/2}}\le C\sqrt{N_h}.
\]
We record why this external estimate is sufficient in the full voltage class, including sequences far from the specified Poisson drive before optimization.

The cap implies \(\|g'\|_2\le\sqrt P\); together with \(|g|=1\) this gives uniform compactness. On any sequence with \(N_h\to0\), the parameters \(\zeta\) stay in a compact subdisk. Otherwise \(B\) would tend in \(L^2\) to a constant along a subsequence, and the nonconstant Fourier part of \(g-B\) tends to zero in \(L^2\) by the seminorm bound. A further uniformly convergent subsequence of \(g\) would have a constant limit despite having degree one, impossible under uniform convergence of circle-valued maps. This argument is uniform on sufficiently small-hole drives at fixed \(P\).

Write \(g-B=c+r\), where \(c\) is the mean. Then \(\|r\|_2=O(\sqrt{N_h})\), \(|c|\le2\), and \(|r|\le4\). In the \(+1\) Fourier coefficient of \(|B+c+r|^2-|B|^2=0\), the terms involving \(r\) are \(O(\|r\|_2)\). The only remaining term is \(B_1\bar c\) because \(B\) is analytic. As \(|B_1|=1-|\zeta|^2\) stays bounded below, \(c=O(\sqrt{N_h})\). Thus the full \(H^{1/2}\) distance is \(O(\sqrt{N_h})\). The \(H^1\) norms of both maps are uniformly bounded, so interpolation to an exponent strictly between \(1/2\) and \(1\) gives uniform sup-norm convergence. The real principal phase of \(g/B\) then lies on a common small arc. Its \(H^{1/2}\) norm is \(O(\sqrt{N_h})\): use the difference quotients for the local logarithm and multiplication by the uniformly smooth \(B^{-1}\).

The angular velocity of \(B_\zeta\) is its Poisson kernel, whose \(+k\) coefficient is \(\bar\zeta^{\,k}\) for \(k\ge1\). The \(+1\) coefficient of the derivative of the relative phase is therefore \(a-\bar\zeta\), and has size \(O(\sqrt{N_h})\) by the phase estimate. Replacing \(B_\zeta\) by \(B_a\) costs \(O(\sqrt{N_h})\) in \(H^{1/2}\) on the compact parameter set. With an irrelevant constant phase removed we have
\[
 g=B_a e^{i\phi},\qquad
 \phi \text{ real and mean zero},\quad
 \|\phi\|_{H^{1/2}}=O(\sqrt{N_h}),\quad \|\phi\|_\infty=o(1).
\]
The projected nonlinear remainder \(P_-[B_a(e^{i\phi}-1-i\phi)]\) is \(o(\sqrt{N_h})\) in \(\dot H^{1/2}\). Indeed the derivative of the residual function of \(\phi\) is \(O(\|\phi\|_\infty)\) on its range, so fractional difference quotients and its value at zero bound the full \(H^{1/2}\) norm; multiplication by \(B_a\) is bounded there. The projection \(P_-\) keeps only negative modes.

\section{Sharp lower bound across all harmonics}
For \(n\ge1\) let \(x_n=i\phi_{-n}=(a^n-\nu_{-n})/n\). Then \(x_1=0\) and \(x_n=a^n/n\) for \(n>M\). Write \(y_n=(iB_a\phi)_{-n}\). The coefficients of \(B_a\) are \(b_0=-a\) and \(b_k=(1-a^2)a^{k-1}\) for \(k\ge1\), so \(y_n=\sum_{k\ge0} b_k x_{n+k}\). The rational identity \(B_a(z)(1-az)=z-a\) gives
\[
 y_n-a y_{n+1}=x_{n+1}-a x_n.
\]
For \(n>M\), subtract \(1/n\) from \(1/(n+k)\) in the convolution, using \(\sum_{k\ge0}b_ka^k=B_a(a)=0\); this yields \(y_n=O_a(a^n/n^2)\). Multiply the recurrence by \(a^{M-n}\) and sum up to \(M\). Using \(x_1=0\) gives
\[
 \sum_{n=1}^M\ell_n y_n=x_{M+1}+a y_{M+1},\quad
 \ell_1=a^{M-1},\qquad \ell_n=(1-a^2)a^{M-n}\quad(2\le n\le M).
\]
Weighted Cauchy--Schwarz then shows
\[
 \sum_{n\ge1} n|y_n|^2
 \ge \frac{|x_{M+1}+a y_{M+1}|^2}{\sum_{n=1}^M \ell_n^2/n}
 =\frac{a^{2M+2}}{(1-a^2)M}(1+o(1)).
\]
For the last equality the numerator is \(a^{2M+2}(M+1)^{-2}(1+O_a(M^{-1}))\). In the denominator set \(j=M-n\): the first half is asymptotic by the geometric sum and domination to \((1-a^2)/M\), with the remaining half exponentially small. This inequality made no choice of the free harmonics \(2,\ldots,M\).

The upper construction below makes near-minimum sequences have \(N_h\to0\). On any such sequence
\(\big|\,\sqrt{N_h}-(\sum n|y_n|^2)^{1/2}\,\big|=o(\sqrt{N_h})\) by the rigidity remainder and \(P_-B_a=0\). Thus the linear inequality gives the claimed nonlinear lower bound. For example, in taking the infimum it suffices to consider sequences with holes at most twice the order of the upper construction; other sequences cannot lower it.

\section{Matching truncated train}
For \(\nu=\nu^{[M]}\), Parseval gives power \(1+2\sum_{k=1}^M a^{2k}<(1+a^2)/(1-a^2)\). The omitted voltage tail has sup norm at most \(2a^{M+1}/(1-a)\), while the untruncated Poisson kernel has minimum \((1-a)/(1+a)\). This proves eventual nonnegativity. After choosing phase relative to \(B_a\), integration of the omitted Fourier modes gives
\(\|\phi\|_{H^{1/2}}=O_a(a^{M+1}/\sqrt M)\) and
\(\|\phi\|_\infty=O_a(a^{M+1}/M)\).
In this case \(x_n=0\) for \(n\le M\), and directly for \(j=0,\ldots,M-1\)
\[
 y_{M-j}=(1-a^2)a^{M+j+1}
               \sum_{k\ge0}\frac{a^{2k}}{M+1+k}.
\]
The sum is asymptotic to \(1/[(1-a^2)M]\), and
\(\sum_{j=0}^{M-1}(M-j)a^{2j}\sim M/(1-a^2)\).
Hence the modes \(1\le n\le M\) give precisely the leading squared norm in the theorem. The tail \(n>M\) is \(O_a(a^{2M+2}/M^3)\) by the earlier pointwise estimate. The nonlinear residual is smaller in norm by the phase bounds. This completes the sharp upper and lower results.

\section{Scope}
Ideal minimum-excitation pulses are established in \cite{Ivanov,KKL}; the experiment of Dubois et al.~\cite{Dubois} supplies the partition-noise context. The finite-chain and finite-time pulse study of McMillan et al.~\cite{McM} uses different constraints. Here the optimized cost is due to the entire hard Fourier cutoff of the \emph{voltage} and the fixed first harmonic, with the exact prefactor of its unavoidable holes. There is no finite-temperature, finite-device, or uniform \(a\to0\) or \(a\to1\) result.

\section*{AI and data disclosures}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

No external datasets were used; the analytical inputs are specified in the article.

\end{document}